\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Low-degree polynomials on permutation matrices: a proof of the Liebler-Zimmermann bound for the regular module over every field, with an equality theorem},pdfauthor={Timothy Werby}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Bij}{\operatorname{Bij}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\dich}{\vec\chi}
\newcommand{\dom}{\trianglelefteq}
\newcommand{\ndom}{\ntrianglelefteq}

\title{Low-degree polynomials on permutation matrices:\\ a proof of the Liebler--Zimmermann bound\\ for the regular module over every field,\\ with an equality theorem}
\author{Timothy Werby\\ {\small Independent Researcher, San Francisco}\\ {\small ORCID 0009-0007-6424-8303}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $F$ be a field and $0\le d\le n$. A polynomial of degree at most $d$ in the entries of an $n\times n$ matrix that is non-zero at some permutation matrix is non-zero at at least $(n-d)!$ permutation matrices. If $n-d\ge3$, equality holds only when the polynomial agrees on permutation matrices with a non-zero multiple of a monomial $x_{i_1j_1}\cdots x_{i_dj_d}$; for $n-d=2$ and $n\ge3$ other polynomials attain the bound. The bound is a case of Theorem~4.6 of Liebler and Zimmermann (1995), whose printed proof uses their Lemma~4.5; that lemma fails already for $n=3$, and for the regular module of $S_n$ for every $n\ge3$ (Proposition~\ref{prop:lemma45}). Our proof instead uses signed sums over Young subgroups, chosen by an acyclic coloring of a digraph, as parity checks. The same argument proves their Theorem~4.6 for the regular module of $S_n$, every partition and field. In characteristic $2$, for the Young type $(2,2,1^{n-4})$ and every $n\ge4$, both the space cut out by these checks and the code of Liebler and Zimmermann strictly contain the span of the Young-coset indicators, so the bound is needed beyond that span.
\end{abstract}

\section{Introduction}

For a permutation $\sigma$ of $[n]=\{1,\dots,n\}$ let $X_\sigma$ be its permutation matrix, $(X_\sigma)_{ij}=1$ if $\sigma(i)=j$ and $0$ otherwise. For a field $F$ and $0\le d\le n$ let $V_d(F)$ be the space of functions $S_n\to F$ of the form $\sigma\mapsto g(X_\sigma)$ with $g\in F[x_{ij}:i,j\in[n]]$ of degree at most $d$. It is spanned by the indicators of the \emph{$d$-cosets} $\{\sigma:\sigma(i_1)=j_1,\dots,\sigma(i_d)=j_d\}$ (distinct $i$'s, distinct $j$'s), each of size $(n-d)!$ (Lemma~\ref{lem:poly}). Theorem~\ref{thm:A} below is the analog for permutation matrices of the fact that a non-zero multilinear polynomial of degree at most $d$ in $n$ variables is non-zero at at least $2^{n-d}$ points of $\{0,1\}^n$ (over $\F_2$, the minimum distance of the Reed--Muller code); equivalently (see after Theorem~\ref{thm:B}), the evaluations at the $n!$ permutation matrices of the polynomials of degree at most $d$ form a code of length $n!$ and minimum distance $(n-d)!$. We also use a space defined by parity checks. For a set partition $\cA$ of $[n]$ (singletons allowed) let $Y_\cA=\prod_{A\in\cA}\Sym(A)$ be its Young subgroup, and for $\sigma\in S_n$ and $f:S_n\to F$ let
\[
\chi_{\sigma,\cA}(f)=\sum_{\pi\in Y_\cA}\sgn(\pi)\,f(\sigma\pi)\qquad\big((\sigma\pi)(i)=\sigma(\pi(i))\big).
\]
Let $W_d(F)$ be the common kernel of the functionals $\chi_{\sigma,\cA}$ over all $\sigma$ and all $\cA$ with at most $n-d-1$ classes. Then $V_d(F)\subseteq W_d(F)$ for every field (Lemma~\ref{lem:certmu}). Equality holds for every field: this follows from a theorem of Grinberg~\cite[Thm.~6.8.48]{Gri} (Theorem~\ref{thm:grinberg}); for characteristic $0$ and $p>n$ it also follows from Proposition~\ref{prop:char0}. The bounds below are proved directly for $W_d(F)$ and $W_\mu(F)$ and do not use this equality.

\begin{theorem}\label{thm:A}
Let $F$ be a field, $n\ge1$ and $0\le d\le n$.
\begin{enumerate}[(a)]
\item Every non-zero $f\in W_d(F)$, in particular every non-zero $f\in V_d(F)$, has at least $(n-d)!$ non-zeros. The indicator of a $d$-coset has exactly $(n-d)!$ non-zeros.
\item Every non-zero $f\in W_d(F)$ has a position $i$ such that $f$ is not identically zero on at least $n-d$ of the $n$ sets $\{\sigma:\sigma(i)=y\}$, $y\in[n]$.
\end{enumerate}
\end{theorem}

\paragraph{Scope.} The bound counts the permutation matrices at which a polynomial of degree at most $d$ is non-zero; it says nothing about other matrices.

\paragraph{The idea.} Fix $f$ and $\sigma$ with $f(\sigma)\ne0$, and draw an arc $u\to v$ between distinct positions $u\ne v$ when $f$ is not identically zero on $\{\rho:\rho(u)=\sigma(v)\}$. If the positions split into classes that each induce an acyclic subdigraph, every non-identity term of the signed sum over the corresponding Young subgroup vanishes, so that sum equals $f(\sigma)$ (Lemma~\ref{lem:key}). For $n-d\le1$ the bound is $1$. Now let $n-d\ge2$ and let $0\ne f\in W_d(F)$ have fewer than $(n-d)!$ non-zeros. By induction on $n$, each set $\{\rho:\rho(u)=y\}$ on which $f$ is not identically zero holds at least $(n-d-1)!$ of them, so for each position $u$ at most $n-d-1$ of the $n$ sets $\{\rho:\rho(u)=y\}$ are of this kind, as $(n-d)\cdot(n-d-1)!=(n-d)!$. One of them is the set with $y=\sigma(u)$, which contains $\sigma$, so $u$ has out-degree at most $n-d-2$. A greedy coloring then splits the positions into $n-d-1$ acyclic classes (Lemma~\ref{lem:dichro}). The check for that partition is $0$ as $f\in W_d(F)$, but it equals $f(\sigma)\ne0$, a contradiction. For Theorem~\ref{thm:B} the case $d=0$ is direct; for $d\ge1$, if the digraph is not weakly connected the support splits along a weak component and induction on $n$ applies, and otherwise it attains the directed Brooks bound and its exceptional digraphs are excluded.

\begin{theorem}\label{thm:B}
Let $F$ be a field, $0\le d\le n$ and $n-d\ge3$. Every $f\in W_d(F)$ with exactly $(n-d)!$ non-zeros is $c\cdot\mathbf 1_C$ for a $d$-coset $C$ and a constant $c\ne0$, where $\mathbf 1_C$ is the indicator function of $C$.
\end{theorem}

For $n-d=2$ and every $n\ge3$ this fails already in $V_d(F)$ (Example~\ref{ex:e2}). So the code $\{(g(X_\sigma))_{\sigma\in S_n}:\deg g\le d\}\subseteq F^{n!}$ has minimum distance $(n-d)!$ for every field, and for $n-d\ge3$ its minimum-weight words are exactly the evaluations of $c\,x_{i_1j_1}\cdots x_{i_dj_d}$ with $c\ne0$, distinct $i$'s and distinct $j$'s.

The bound extends from the hook type $(n-d,1^d)$ to every Young type. For a partition $\mu$ of $n$, a \emph{Young coset of type $\mu$} is a set $\{\rho\in S_n:\rho(A_j)=B_j\text{ for all }j\}$, where $(A_j)$ and $(B_j)$ are set partitions of $[n]$ with $|A_j|=|B_j|=\mu_j$; it has $\prod_j\mu_j!$ elements. Let $U_\mu(F)$ be the span of their indicators, and $W_\mu(F)$ the common kernel of the $\chi_{\sigma,\cA}$ for all $\sigma$ and all $\cA$ whose type $\theta$ (the partition formed by the class sizes) satisfies $\mu\ndom\theta'$; here $\dom$ is the dominance order and $\theta'$ the conjugate partition. For example, for $n=4$ and $\mu=(2,2)$ the set $\{\rho:\rho(\{1,2\})=\{1,2\},\ \rho(\{3,4\})=\{3,4\}\}$ is a Young coset of type $\mu$ with $4$ elements, and the types $\theta$ with $\mu\ndom\theta'$ are $(4)$ and $(3,1)$, with $\theta'=(1^4)$ and $(2,1,1)$; so $W_{(2,2)}(F)$ is cut out by the checks over the partition with one class and over the partitions with classes of sizes $3$ and $1$. For $\mu=(n-d,1^d)$ with $0\le d\le n-1$ these are $V_d(F)$ and $W_d(F)$ (Lemma~\ref{lem:hook}); for $d=n$, $V_n(F)=W_n(F)$ is the space of all functions, which is $U_{(1^n)}(F)=W_{(1^n)}(F)$.

\begin{theorem}\label{thm:C}
Let $F$ be a field, $n\ge1$ and $\mu$ a partition of $n$. Every non-zero $f\in W_\mu(F)$, in particular every non-zero $f\in U_\mu(F)$, has at least $\prod_j\mu_j!$ non-zeros, and a position $i$ such that $f$ is not identically zero on at least $\mu_1$ of the sets $\{\sigma:\sigma(i)=y\}$, $y\in[n]$. The indicator of a Young coset of type $\mu$ has exactly $\prod_j\mu_j!$ non-zeros.
\end{theorem}

In characteristic $2$, $W_\mu(F)\ne U_\mu(F)$ for $\mu=(2,2,1^{n-4})$ and every $n\ge4$ (Proposition~\ref{prop:w22}). This is why the bounds are proved for $W_\mu$ and not only for $U_\mu$: the code of Liebler and Zimmermann below, with signs, equals $W_{\lambda'}(K)$ (Corollary~\ref{cor:lz}), and in characteristic $2$, for $\lambda'=(2,2,1^{n-4})$, it is not contained in $U_{\lambda'}(K)$ (end of Section~\ref{sec:char2}). By Grinberg's theorem, $W_\mu(F)=\sum_{\kappa\trianglerighteq\mu}U_\kappa(F)$ for every field (Theorem~\ref{thm:grinberg}); for the hook types this sum is $U_\mu(F)$.

\paragraph{Relation to Liebler and Zimmermann.} Liebler and Zimmermann~\cite{LZ} study, for a field $K$ and partitions $\lambda,\nu$ of $n$, a code $KB^\nu\kappa_\lambda$ inside the permutation module of $S_n$ on the set $B^\nu$ of sequences of type $\nu$, the sequences of length $n$ in which each value $s$ occurs $\nu_s$ times; $S_n$ acts by permuting places. The code is the extension to $K$ of the pure closure (the elements with a positive integer multiple in the span) of the $\Z$-span of the elements $x\kappa_{l'}\pi$ with $x\in B^\nu$ and $\pi\in S_n$, where $\kappa_{l'}$ is the signed sum of the place permutations fixing a sequence $l'$ of type $\lambda'$ (Section~\ref{sec:young}). For $\nu=(1^n)$ the sequences of type $\nu$ are the $n!$ permutations, and the permutation module is the regular module $K[S_n]$. Their Theorem~4.6~\cite[p.~63]{LZ} states that the minimum weight of $KB^\nu\kappa_\lambda$ is $\prod_{s\ge1}s^{\lambda_s}=\prod_s\lambda'_s!$, for every field; this concerns the non-zero codes, since some codes are zero (for $n=2$, $\lambda=(1,1)$ and $\nu=(2)$ the only sequence is $11$, and its signed generator $11-11$ is $0$). Its printed proof is an induction on $n$ that applies, at every step, their Lemma~4.5: a non-zero word $c$ has $p_t(c)\ne0$ for at least $\lambda'_1$ values $t$, where $p_t$ keeps the sequences with last entry $t$ (\cite{LZ} writes $\pi_t$). That lemma fails already for $n=3$, both at $\nu=(1^3)$ and at $\nu=\lambda=(2,1)$ (Proposition~\ref{prop:lemma45}). For $\nu=(1^n)$ the code, with every coordinate multiplied by the sign of the permutation, contains $U_{\lambda'}(K)$ and equals $W_{\lambda'}(K)$ (Corollary~\ref{cor:lz}; the equality uses Grinberg's theorem). So Theorem~\ref{thm:C} re-proves their Theorem~4.6 at $\nu=(1^n)$ for every $\lambda$ and every field, by an argument independent of Lemma~4.5, and for $0\le d\le n-1$ its hook case $\lambda=(d+1,1^{n-d-1})$ is the bound $(n-d)!$ of Theorem~\ref{thm:A}(a), as the code is then $\sgn\odot W_d(K)=\sgn\odot V_d(K)$; the second statement of Theorem~\ref{thm:C} is the form of Lemma~4.5 that holds at $\nu=(1^n)$, with the last position replaced by a suitable one. Theorem~\ref{thm:C} concerns functions on $S_n$ itself; it does not give their Theorem~4.6 for the permutation modules of sequences with repeated entries ($\nu\ne(1^n)$).

For every $\nu$ the code is zero unless $\lambda\trianglerighteq\nu$~\cite[Thm.~2.4(3)]{LZ}, and for $\nu\ne(1^n)$ the cases of their Theorem~4.6 with a published proof that does not use Lemma~4.5, as far as we know, are these (the first three rows cover every $\nu$ with at most two parts):
\begin{center}
\small
\begin{tabular}{ll}
case & published proof that does not use Lemma~4.5\\\hline
$\lambda=(n)$: the code is all of $KB^\nu$ & minimum weight $1$\\
$\nu=\lambda$: the code is the Specht module & their Theorem~4.4\\
$\nu=(n-k,k)$, $\lambda=(n-\ell,\ell)$, $0<\ell\le k\le n/2$ & their Theorem~3.1~\cite[p.~57]{LZ}, induction on $k-\ell$\\
$\nu$ with $\ge3$ parts, $\lambda\trianglerighteq\nu$, $\nu\ne(1^n)$, $\nu\ne\lambda$, $\lambda\ne(n)$ & none known to us
\end{tabular}
\end{center}
In the last row the printed argument for Theorem~4.6, which applies Lemma~4.5, is the only published one we know, and this note does not cover these cases.

\paragraph{Related work.} Over the reals, $V_d(\mathbb R)$ is the space of functions of degree at most $d$ on $S_n$~\cite{EFP,DFLLV}, the sum of the isotypic components with $\lambda_1\ge n-d$~\cite[Thm.~7]{EFP}. Ellis, Friedgut and Pilpel~\cite[Thm.~28]{EFP} show that a non-negative function in $V_1(\mathbb R)$ is a non-negative combination of $1$-coset indicators, which gives the bound $(n-1)!$ for such functions. Kabanov, Konstantinova, Shalaginov and Valyuzhenich~\cite[Thm.~2]{KKSV} show that the eigenfunctions of the Star graph for its second largest eigenvalue, a subspace of $V_1(\mathbb R)$, have at least $2(n-1)!$ non-zeros for $n\ge8$ and $n=3$. For binary Coxeter codes~\cite{CB}, the spans over $\F_2$ of the cosets of the standard parabolic subgroups of a fixed rank, Barg, Gashi and Xu~\cite[Thm.~1.1]{BGX} prove that the minimum distance is the order of the smallest such subgroup; for $S_n$ and every $n\ge2$ the code of the rank-one cosets equals $V_{n-2}(\F_2)$, since both are spanned by the pairs $\{\rho,\rho\tau\}$ for a set of transpositions $\tau$ that generates $S_n$, so both consist of all words of even weight. At other ranks the codes can differ from every $V_d(\F_2)$: for $S_4$ the code of the rank-two cosets has minimum distance $4$, the order of $\langle(1\,2),(3\,4)\rangle$, which is $(4-d)!$ for no $d$. Like James's kernel intersection theorem for Specht modules~\cite[17.18]{Jam78}, $W_\mu(F)$ is a common kernel of explicit integral maps.

By Corollary~\ref{cor:lz}, the bound for $W_\mu(F)$ is the case $\nu=(1^n)$ of~\cite[Thm.~4.6]{LZ} after the sign twist, and the bound for $W_d(F)=V_d(F)$ is its hook case; these bounds are stated in~\cite{LZ}. To our knowledge, Theorem~\ref{thm:A}(b) and the corresponding position statement of Theorem~\ref{thm:C}, Theorem~\ref{thm:B}, and the move-digraph proof of~\cite[Thm.~4.6]{LZ} at $\nu=(1^n)$, which does not use~\cite[Lemma~4.5]{LZ}, are new.

\section{Notation and the Young checks}\label{sec:prelim}

Since the induction restricts to blocks, we work with bijections between two sets. For finite sets $P,Q$ with $|P|=|Q|=n$ let $\Bij(P,Q)$ be the set of bijections $P\to Q$; elements of $P$ are \emph{positions}, elements of $Q$ \emph{values}. For $\sigma\in\Bij(P,Q)$ and $\pi\in\Sym(P)$, $\sigma\pi=\sigma\circ\pi$. For $f:\Bij(P,Q)\to F$ let $\supp f=\{\sigma:f(\sigma)\ne0\}$. For a set $C$, $\mathbf 1_C$ is its indicator function, and $\delta_\rho=\mathbf 1_{\{\rho\}}$; for a statement $S$, $[S]$ is $1$ if $S$ holds and $0$ otherwise; for a partition $\gamma$, $\gamma+e_1$ is $\gamma$ with its first part increased by $1$.
\begin{itemize}[label=$\bullet$]
\item A \emph{$k$-coset} is $\{\sigma:\sigma(i_l)=j_l,\ 1\le l\le k\}$ with distinct $i_l\in P$ and distinct $j_l\in Q$; it has $(n-k)!$ elements. $V_d(F)$ is the span of the indicators of the $d$-cosets ($0\le d\le n$).
\item The \emph{block} $B_{i,y}=\{\sigma:\sigma(i)=y\}$ is identified with $\Bij(P\setminus\{i\},Q\setminus\{y\})$ by restriction. The blocks $B_{i,y}$, $y\in Q$, partition $\Bij(P,Q)$ (the \emph{row} of $i$), and so do the blocks $B_{i,y}$, $i\in P$ (the \emph{column} of $y$). We say $f$ is \emph{non-zero on} $B_{i,y}$ if $f|_{B_{i,y}}\not\equiv0$.
\item For a set partition $\cA$ of $P$ with $\ell(\cA)$ classes and type $\theta$, $Y_\cA=\{\pi\in\Sym(P):\pi(A)=A\ \forall A\in\cA\}$, and the \emph{Young check} at $\sigma$ is $\chi_{\sigma,\cA}(f)=\sum_{\pi\in Y_\cA}\sgn(\pi)f(\sigma\pi)$. Write $S_k(\mu)=\mu_1+\dots+\mu_k$; $\mu\dom\gamma$ means $S_k(\mu)\le S_k(\gamma)$ for all $k$. Then $\theta'_1=\ell(\cA)$ and $S_k(\theta')=\sum_{A\in\cA}\min(|A|,k)$.
\item For a partition $\mu$ of $n$, $W_\mu(F)$ is the set of $f$ with $\chi_{\sigma,\cA}(f)=0$ for all $\sigma$ and all $\cA$ of type $\theta$ with $\mu\ndom\theta'$, and $U_\mu(F)$ is the span of the indicators of the Young cosets $xY_\cB$, $\cB$ of type $\mu$. For an integer $d$, $W_d(F)$ is the set of $f$ with $\chi_{\sigma,\cA}(f)=0$ for all $\sigma$ and all $\cA$ with $\ell(\cA)\le n-d-1$. So $W_d(F)$ consists of all functions if $d\ge n-1$ and $n\ge1$ (a partition of a non-empty set has at least one class), and $W_d(F)=\{0\}$ if $d<0$ (the partition into singletons has $n$ classes, and its check is $f(\sigma)$). For example, for $n=3$ and $d=1$ the only set partition with at most one class is $\{P\}$, and on $S_3$, $\chi_{\sigma,\{P\}}(f)=\sgn(\sigma)\sum_{\pi\in S_3}\sgn(\pi)f(\pi)$; so $W_1(F)=\{f:\sum_\pi\sgn(\pi)f(\pi)=0\}$. It contains the indicator of each $1$-coset $\{\sigma:\sigma(i)=j\}$, which consists of one even and one odd permutation, and no function with a single non-zero, in line with the bound $(3-1)!=2$ of Theorem~\ref{thm:A}(a).
\item The \emph{move digraph} $N_\sigma=N_\sigma(f)$ has vertex set $P$ and an arc $u\to v$ ($u\ne v$) exactly when $f$ is non-zero on $B_{u,\sigma(v)}$. For example, if $n=3$ and $f$ is the indicator of $\{\sigma:\sigma(1)=1\}$, then $N_{\mathrm{id}}$ has the arcs $2\to3$ and $3\to2$ and no others, so it has no partition into one acyclic class. A digraph is \emph{symmetric} if $v\to u$ is an arc whenever $u\to v$ is; a \emph{digon} is a pair of arcs $u\to v$, $v\to u$; a \emph{weak component} is a connected component of the underlying undirected graph, and the digraph is \emph{weakly connected} if it has one weak component; the \emph{symmetric cycle} $u_1\leftrightarrow u_2\leftrightarrow\cdots\leftrightarrow u_n\leftrightarrow u_1$ on $P$ ($n\ge3$) has the $2n$ arcs $u_i\to u_{i\pm1}$, indices modulo $n$.
\end{itemize}

\begin{lemma}\label{lem:poly}
For every field $F$ and $0\le d\le n$, $\{\sigma\mapsto g(X_\sigma):g\in F[x_{ij}],\ \deg g\le d\}=V_d(F)$.
\end{lemma}

\begin{proof}
A monomial $x_{i_1j_1}\cdots x_{i_kj_k}$ ($k\le d$, repetitions allowed) takes the value $1$ at $X_\sigma$ exactly when $\sigma(i_l)=j_l$ for all $l$, so it evaluates to the indicator of the empty set or of a $k'$-coset with $k'\le k$. A $k'$-coset with $k'<d\le n$ is the disjoint union of the $d$-cosets obtained by adding conditions at $d-k'$ further positions. Conversely, a $d$-coset indicator is the value of a monomial of degree $d$.
\end{proof}

\begin{lemma}\label{lem:hook}
For $0\le d\le n-1$ and $\mu=(n-d,1^d)$: $\mu\dom\theta'$ if and only if $\ell(\cA)\ge n-d$. Hence $W_\mu(F)=W_d(F)$ and $U_\mu(F)=V_d(F)$.
\end{lemma}

\begin{proof}
$S_1(\mu)=n-d$ and $\theta'_1=\ell(\cA)$ give one direction. Conversely, if $\theta'_1\ge n-d$ then $S_k(\theta')\ge\min(n,\theta'_1+k-1)\ge S_k(\mu)$ for every $k$. A Young coset of type $(n-d,1^d)$ is a $d$-coset.
\end{proof}

\begin{lemma}\label{lem:certmu}
For every field $F$ and every partition $\mu$, $U_\mu(F)\subseteq W_\mu(F)$; in fact every check defining $W_\mu$ vanishes in $\Z$ on every Young-coset indicator of type $\mu$. In particular $V_d(F)\subseteq W_d(F)$.
\end{lemma}

\begin{proof}
Let $C=xY_\cB$ with $\cB$ of type $\mu$, and $\cA$ of type $\theta$ with $\mu\ndom\theta'$. In $\Z$, $\chi_{\sigma,\cA}(\mathbf 1_C)=\sum_{\pi\in Y_\cA}\sgn(\pi)[\pi\in\sigma^{-1}xY_\cB]$. If some $\pi_0\in Y_\cA$ lies in $\sigma^{-1}xY_\cB$, the qualifying $\pi$ form $\pi_0(Y_\cA\cap Y_\cB)$ with $Y_\cA\cap Y_\cB=\prod_{A,B}\Sym(A\cap B)$, and the sum is $\pm$ a product of signed sums over symmetric groups, which is $0$ unless $|A\cap B|\le1$ for all $A\in\cA$, $B\in\cB$. In that case, for every $k$, $S_k(\mu)$ counts the elements of the $k$ largest classes of $\cB$, and each class $A$ meets them in at most $\min(|A|,k)$ elements, so $S_k(\mu)\le S_k(\theta')$ and $\mu\dom\theta'$, a contradiction. The last claim is Lemma~\ref{lem:hook} for $d\le n-1$; for $d=n$, $W_n(F)$ consists of all functions.
\end{proof}

\begin{lemma}\label{lem:restrictmu}
Let $\mu_1\ge2$, $r=\max\{j:\mu_j=\mu_1\}$, and let $\mu^-$ be $\mu$ with one box removed from row $r$ ($r$ is the last row of length $\mu_1$, so $\mu^-$ is again a partition), so $\prod_j\mu^-_j!=\prod_j\mu_j!/\mu_1$. If $f\in W_\mu(F)$ on $\Bij(P,Q)$, then $f|_{B_{i,y}}\in W_{\mu^-}(F)$ for all $i,y$. In particular, if $f\in W_d(F)$ with $d\le n-2$, then $f|_{B_{i,y}}\in W_d(F)$.
\end{lemma}

For example, $\mu=(3,3,1)$ has $r=2$ and $\mu^-=(3,2,1)$, and $\prod_j\mu^-_j!=12=36/3=\prod_j\mu_j!/\mu_1$.

\begin{proof}
A check of $\Bij(P\setminus\{i\},Q\setminus\{y\})$ with a partition $\tilde\cA$ of type $\tilde\theta$ and a base point in $B_{i,y}$ is the check of $\Bij(P,Q)$ with $\cA=\tilde\cA\cup\{\{i\}\}$ (the same terms and signs, as $Y_\cA$ fixes $i$), whose type $\theta$ has $\theta'=\tilde\theta'+e_1$. We show that $\mu\dom\tilde\theta'+e_1$ implies $\mu^-\dom\tilde\theta'$; then every check defining $W_{\mu^-}$ comes from one defining $W_\mu$. Assume $\mu\dom\tilde\theta'+e_1$, that is, $S_k(\mu)\le S_k(\tilde\theta')+1$ for every $k\ge1$. For $k\ge r$, $S_k(\mu^-)=S_k(\mu)-1\le S_k(\tilde\theta')$. For $k<r$, $S_k(\mu^-)=k\mu_1$; if $S_k(\tilde\theta')\le k\mu_1-1$, then $\tilde\theta'_k\le\mu_1-1$, hence $\tilde\theta'_j\le\mu_1-1$ for all $j\ge k$, and $r\mu_1=S_r(\mu)\le S_r(\tilde\theta')+1\le k\mu_1+(r-k)(\mu_1-1)<r\mu_1$, a contradiction. For the last claim, if $d<0$ then $W_d(F)=\{0\}$, so $f=0$. If $0\le d\le n-2$, let $\mu=(n-d,1^d)$; then $r=1$ and $\mu^-=(n-1-d,1^d)$, and Lemma~\ref{lem:hook}, applied on $n$ and on $n-1$ points (as $d\le(n-1)-1$), gives $W_\mu(F)=W_d(F)$ and $W_{\mu^-}(F)=W_d(F)$.
\end{proof}

\section{The bound}\label{sec:bound}

\begin{lemma}\label{lem:key}
Let $f:\Bij(P,Q)\to F$, $\sigma\in\Bij(P,Q)$, and let $\cA$ be a set partition of $P$ each of whose classes induces an acyclic subdigraph of $N_\sigma(f)$. Then $\chi_{\sigma,\cA}(f)=f(\sigma)$.
\end{lemma}

\begin{proof}
Let $\pi\in Y_\cA$, $\pi\ne\mathrm{id}$. Some cycle $(a_1\,a_2\,\cdots\,a_m)$ of $\pi$ with $m\ge2$ lies in one class $A$. The pairs $a_1\to a_2\to\cdots\to a_m\to a_1$ would form a directed cycle (a digon if $m=2$) on vertices of $A$, so one of them, $a\to\pi(a)$, is not an arc of $N_\sigma$: $f$ vanishes on $B_{a,\sigma(\pi(a))}$. Since $(\sigma\pi)(a)=\sigma(\pi(a))$, the point $\sigma\pi$ lies in that block and $f(\sigma\pi)=0$. Only the term $\pi=\mathrm{id}$ remains.
\end{proof}

\begin{lemma}\label{lem:dichro}
If every vertex of a finite loopless digraph $N$ has out-degree at most $k$, its vertex set splits into $k+1$ classes (some possibly empty), each inducing an acyclic subdigraph.
\end{lemma}

\begin{proof}
Induction on the number of vertices. Remove a vertex $v$ and split the rest into $k+1$ acyclic classes. Some class $X$ contains no out-neighbor of $v$; then $X\cup\{v\}$ is acyclic, since a directed cycle through $v$ would leave $v$ along an arc into $X$.
\end{proof}

With the dichromatic number $\dich(N)$, the least number of classes in such a partition~\cite{NL82}, Lemma~\ref{lem:dichro} says $\dich(N)\le k+1$.

\begin{corollary}\label{cor:acyc}
If $f\in W_\mu(F)$ and $f(\sigma)\ne0$, then $\dich(N_\sigma(f))\ge\mu_1$. If $f\in W_d(F)$ and $f(\sigma)\ne0$, then $\dich(N_\sigma(f))\ge n-d$.
\end{corollary}

\begin{proof}
A partition $\cA$ of $P$ into $\ell(\cA)<\mu_1$ classes, each acyclic in $N_\sigma$, has $S_1(\theta')<S_1(\mu)$, so $\mu\ndom\theta'$, and Lemma~\ref{lem:key} would give $0=\chi_{\sigma,\cA}(f)=f(\sigma)$. The same argument with $\ell(\cA)\le n-d-1$ gives the second claim.
\end{proof}

\begin{theorem}[Theorem~\ref{thm:C} on $\Bij(P,Q)$]\label{thm:young}
Let $F$ be a field, $n\ge1$, $\mu$ a partition of $n$ and $0\ne f\in W_\mu(F)$ on $\Bij(P,Q)$.
\begin{enumerate}[(a)]
\item Some row contains at least $\mu_1$ blocks on which $f$ is non-zero.
\item $|\supp f|\ge\prod_j\mu_j!$, with equality for the indicator of a Young coset of type $\mu$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) If $\mu_1=1$ this says $f\ne0$. Let $\mu_1\ge2$, suppose every row has at most $\mu_1-1$ blocks on which $f$ is non-zero, and let $\sigma\in\supp f$. As $f$ is non-zero on $B_{u,\sigma(u)}\ni\sigma$, and the out-neighbors of $u$ in $N_\sigma$ are the $v\ne u$ with $f$ non-zero on $B_{u,\sigma(v)}$, every out-degree is at most $\mu_1-2$. By Lemma~\ref{lem:dichro}, $\dich(N_\sigma)\le\mu_1-1$, against Corollary~\ref{cor:acyc}.

(b) Induction on $n$; if $\mu_1=1$ the bound is $1$. Let $\mu_1\ge2$ and suppose $0<|\supp f|<\mu_1\prod_j\mu^-_j!$. By Lemma~\ref{lem:restrictmu} and induction, each block on which $f$ is non-zero contains at least $\prod_j\mu^-_j!$ points of $\supp f$. The blocks of a row are disjoint, so every row has at most $\mu_1-1$ such blocks, against (a). A Young-coset indicator lies in $U_\mu(F)\subseteq W_\mu(F)$ (Lemma~\ref{lem:certmu}).
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:A} and~\ref{thm:C}]
Theorem~\ref{thm:C} is Theorem~\ref{thm:young}. For Theorem~\ref{thm:A} and $d\le n-1$, apply it to $\mu=(n-d,1^d)$, with Lemmas~\ref{lem:hook} and~\ref{lem:certmu}; for $d=n$ the claims say only that $f\ne0$.
\end{proof}

\section{Equality}\label{sec:eq}

We prove Theorem~\ref{thm:B} on $\Bij(P,Q)$ (Theorem~\ref{thm:eq}) by induction on $n$ with $e=n-d\ge3$ fixed; the base case $n=e$ is direct, so let $n>e$. Lemma~\ref{lem:deg} bounds the in- and out-degrees of $N_\sigma$ by $e-1$ and gives $\dich(N_\sigma)\ge e$. If some $N_\sigma$ is not weakly connected, Lemma~\ref{lem:component} puts $\supp f$ inside $\{\rho:\rho(U)=\sigma(U)\}$ for a weak component $U$; Lemma~\ref{lem:split}, built on Lemma~\ref{lem:tensor}, then shows that all points of $\supp f$ have the same restriction to $U$ or all have the same restriction to $P\setminus U$, and induction on a smaller set finishes. If every $N_\sigma$ is weakly connected, the directed Brooks theorem (Theorem~\ref{thm:brooks}) forces $N_\sigma$ to be a symmetric odd cycle with $e=3$, which Lemma~\ref{lem:cycle} rules out.

\begin{lemma}\label{lem:deg}
Let $e=n-d\ge2$, $f\in W_d(F)$ with exactly $e!$ non-zeros and $\sigma\in\supp f$. Then every row and every column contains at most $e$ blocks on which $f$ is non-zero, every vertex of $N_\sigma$ has in- and out-degree at most $e-1$, and $\dich(N_\sigma)\ge e$.
\end{lemma}

\begin{proof}
Each block on which $f$ is non-zero contains at least $(e-1)!$ points of $\supp f$ (Lemma~\ref{lem:restrictmu} and Theorem~\ref{thm:A}), the blocks of a row, or of a column, are disjoint, and $(e+1)(e-1)!>e!$. The out-degree of $u$ is the number of non-zero blocks in the row of $u$ minus one, and the in-degree of $v$ is the number of non-zero blocks in the column of $\sigma(v)$ minus one. The last claim is Corollary~\ref{cor:acyc}.
\end{proof}

\begin{lemma}\label{lem:component}
Let $\sigma\in\supp f$ and let $H\subseteq P$ be a weak component of $N_\sigma(f)$. Then $\rho(H)=\sigma(H)$ for every $\rho\in\supp f$.
\end{lemma}

\begin{proof}
Let $u\in H$. As $f(\rho)\ne0$, $f$ is non-zero on $B_{u,\rho(u)}$, so $\rho(u)=\sigma(v)$ with $v=u$ or $u\to v$; in both cases $v\in H$. So $\rho(H)\subseteq\sigma(H)$, and the two sets have the same size.
\end{proof}

For $U\subseteq P$, $T\subseteq Q$ with $|U|=|T|=m$ put $Z_{U,T}=\{\rho:\rho(U)=T\}$, and write $\rho\in Z_{U,T}$ as the pair $(\alpha,\beta)$ of its restrictions $\alpha\in\Bij(U,T)$, $\beta\in\Bij(P\setminus U,Q\setminus T)$. A function $f$ with $\supp f\subseteq Z_{U,T}$ is read as $g(\alpha,\beta)=f(\rho)$.

\begin{lemma}\label{lem:tensor}
Let $e=n-d\ge2$, $f\in W_d(F)$ with $\supp f\subseteq Z_{U,T}$, and let $\cA_1$, $\cA_2$ be set partitions of $U$ and of $P\setminus U$, each with at most $e-1$ classes. Then for all $\alpha_0,\beta_0$,
\[
\sum_{\pi_1\in Y_{\cA_1},\ \pi_2\in Y_{\cA_2}}\sgn(\pi_1)\sgn(\pi_2)\,g(\alpha_0\pi_1,\beta_0\pi_2)=0.
\]
Consequently, for every check $\psi$ on $\Bij(P\setminus U,Q\setminus T)$ with at most $e-1$ classes, $h_\psi(\alpha)=\psi(g(\alpha,\cdot))$ lies in $W_{m-e}(F)$ on $\Bij(U,T)$, and symmetrically with $U$ and $P\setminus U$ exchanged.
\end{lemma}

\begin{proof}
Label the classes $C_1,\dots,C_{e-1}$ of $\cA_1$ and $D_1,\dots,D_{e-1}$ of $\cA_2$, padding with empty sets, and let $\cA$ consist of the non-empty sets $C_j\cup D_j$. Then $\ell(\cA)\le e-1=n-d-1$, so $\chi_{\rho_0,\cA}(f)=0$ for $\rho_0=(\alpha_0,\beta_0)$. A term with $\pi(U)\ne U$ has $\rho_0\pi\notin Z_{U,T}$, where $f=0$. A $\pi\in Y_\cA$ with $\pi(U)=U$ preserves every $C_j$ and every $D_j$, so it is $\pi_1\pi_2$ with $\pi_1\in Y_{\cA_1}$, $\pi_2\in Y_{\cA_2}$, $\sgn(\pi_1\pi_2)=\sgn(\pi_1)\sgn(\pi_2)$ and $\rho_0\pi_1\pi_2=(\alpha_0\pi_1,\beta_0\pi_2)$. The checks on $\Bij(U,T)$ with at most $e-1$ classes are exactly those defining $W_{m-e}(F)$ there.
\end{proof}

\begin{lemma}\label{lem:split}
Let $e=n-d\ge3$, $f\in W_d(F)$ with exactly $e!$ non-zeros, and $\supp f\subseteq Z_{U,T}$ with $1\le|U|\le n-1$. Then all points of $\supp f$ have the same $\alpha$-part, or all have the same $\beta$-part.
\end{lemma}

\begin{proof}
Write $\supp f=\{(\alpha_t,\beta_t):1\le t\le e!\}$, $c_t=g(\alpha_t,\beta_t)$, and $\mathcal{S}=\{\alpha_t\}$. For each check $\psi$ as in Lemma~\ref{lem:tensor}, $\supp h_\psi\subseteq\mathcal S$, and $h_\psi\in W_{m-e}(F)$ has, if non-zero, at least $e!$ non-zeros (Theorem~\ref{thm:A} if $m\ge e$; if $m<e$ then $W_{m-e}=\{0\}$).
If $|\mathcal S|<e!$, that is, if fewer than $e!$ distinct $\alpha$-parts occur in $\supp f$, every $h_\psi$ is $0$, so, on $\Bij(P\setminus U,Q\setminus T)$,
\begin{equation}\label{eq:fewalpha}
g(\alpha,\cdot)\in W_{n-m-e}(F)\quad\text{for every }\alpha\in\Bij(U,T),\tag{$\ast$}
\end{equation}
and each $g(\alpha,\cdot)$ has $0$ or at least $e!$ non-zeros. Their supports partition the $e!$ points of $\supp f$, so one $\alpha$ carries all of them.
If $|\mathcal S|=e!$, suppose $\beta_s\ne\beta_t$. Then $n-m\ge2$; pick $x\in P\setminus U$ with $\beta_s(x)\ne\beta_t(x)$ and let $\psi=\chi_{\beta_s,\cA_2}$ with the two classes $\cA_2=\{\{x\},(P\setminus U)\setminus\{x\}\}$, allowed as $2\le e-1$. For a bijection $\beta$, $\psi(\delta_\beta)\ne0$ exactly when $\beta_s^{-1}\beta$ fixes $x$, so $\psi(\delta_{\beta_s})=1$ and $\psi(\delta_{\beta_t})=0$. Since $g(\alpha_s,\cdot)=c_s\delta_{\beta_s}$, $h_\psi(\alpha_s)=c_s\ne0$ and $h_\psi(\alpha_t)=0$: a non-zero element of $W_{m-e}(F)$ with fewer than $e!$ non-zeros, a contradiction. So all $\beta_t$ are equal.
\end{proof}

\begin{lemma}\label{lem:cycle}
Let $n\ge5$ be odd, $f:\Bij(P,Q)\to F$, $\sigma\in\supp f$, and suppose $N_\sigma(f)$ is the symmetric cycle $u_1\leftrightarrow u_2\leftrightarrow\cdots\leftrightarrow u_n\leftrightarrow u_1$ on $P$. Then for every $\rho\in\supp f$ with $\rho\ne\sigma$, the digraph $N_\rho(f)$ is not symmetric.
\end{lemma}

\begin{proof}
Indices are taken modulo $n$. Let $\rho\in\supp f$ with $\rho\ne\sigma$; we find an arc of $N_\rho$ whose reverse is not an arc. The non-zero blocks of the row of $u_i$ are exactly those at the values $\sigma(u_{i-1}),\sigma(u_i),\sigma(u_{i+1})$: $f$ is non-zero on $B_{u_i,\sigma(u_i)}$, which contains $\sigma$, the arcs $u_i\to u_{i\pm1}$ of $N_\sigma$ give the other two, and $N_\sigma$ has no other arcs leaving $u_i$. Define $\pi\in\Sym(\Z_n)$ by $\rho(u_j)=\sigma(u_{\pi(j)})$; then $\pi(j)-j\in\{-1,0,1\}$ for all $j$, as $f$ is non-zero on the block $B_{u_j,\rho(u_j)}$, which contains $\rho$. Such a $\pi$ is the identity, the rotation $r:j\mapsto j+1$, $r^{-1}$, or a non-empty product of disjoint transpositions $(j\ j{+}1)$: if $\pi(j)=j+1$ then $\pi(j+1)\in\{j,j+2\}$, and a run $\pi(j)=j+1,\ \pi(j+1)=j+2,\dots$ that does not close with a transposition continues around $\Z_n$, giving $r$; the same for $r^{-1}$. In $N_\rho$, $u_i\to u_j$ exactly when $j\ne i$ and $\pi(j)\in\{i-1,i,i+1\}$; write $\mathrm{out}(i)$ for the set of such $j$. As $\rho\ne\sigma$, $\pi\ne\mathrm{id}$, so one of the following cases holds.

\emph{Case 1: $\pi=r$ or $\pi=r^{-1}$.} If $\pi=r$, then $\mathrm{out}(i)=\{i-2,i-1\}$ and $\mathrm{out}(i-1)=\{i-3,i-2\}\not\ni i$ since $n\ge5$; $r^{-1}$ is the mirror image.

\emph{Case 2: $\pi$ contains a transposition $(i\ i{+}1)$.} Then $\mathrm{out}(i)=\{\pi^{-1}(i-1),i+1\}$, and $\pi(i-1)\in\{i-2,i-1\}$ as $\pi(i+1)=i$.

\emph{Case 2a: $\pi(i-1)=i-1$.} Then $i\to i-1$ and $\mathrm{out}(i-1)=\{\pi^{-1}(i-2),i+1\}$ with $\pi^{-1}(i-2)\in\{i-3,i-2\}$, so $i\notin\mathrm{out}(i-1)$.

\emph{Case 2b: $\pi(i-1)=i-2$.} Then $(i{-}2\ i{-}1)$ is a transposition of $\pi$, $i\to i-2$, and $\mathrm{out}(i-2)=\{\pi^{-1}(i-3),i-1\}$ with $\pi^{-1}(i-3)\in\{i-4,i-3\}$, so $i\notin\mathrm{out}(i-2)$ since $n\ge5$. In every case some arc of $N_\rho$ has no reverse arc.
\end{proof}

\begin{theorem}[{Directed Brooks theorem; Harutyunyan and Mohar~\cite{HM11}, see also~\cite{Moh10}; as stated in~\cite[Thm.~1.2]{AA}}]\label{thm:brooks}
Let $G$ be a finite loopless digraph that is connected as an undirected graph, and let $\Delta_{\max}(G)$ be the largest in- or out-degree of a vertex of $G$. If $G$ has at least two vertices, then $\dich(G)\le\Delta_{\max}(G)+1$, with equality if and only if $G$ is a directed cycle, a symmetric cycle of odd length, or a symmetric complete digraph on at least $4$ vertices.
\end{theorem}

\begin{theorem}[Theorem~\ref{thm:B} on $\Bij(P,Q)$]\label{thm:eq}
Let $F$ be a field and $0\le d\le n$ with $e=n-d\ge3$. Every $f\in W_d(F)$ with exactly $e!$ non-zeros is $c\cdot\mathbf 1_C$ for a $d$-coset $C$ and $c\in F\setminus\{0\}$.
\end{theorem}

\begin{proof}
Induction on $n$ for fixed $e$. If $n=e$, then $d=0$, the partitions $\{\{a,b\}\}\cup\{\{x\}:x\ne a,b\}$ have $n-1$ classes, their checks say $f(\sigma)=f(\sigma\,(a\ b))$, and so $f$ is a constant $c$ times the indicator of the $0$-coset $\Bij(P,Q)$. Let $n>e$. By Lemma~\ref{lem:deg}, $\Delta_{\max}(N_\sigma)\le e-1$ and $\dich(N_\sigma)\ge e$ for every $\sigma\in\supp f$.

\emph{Case A: some $\sigma\in\supp f$ has $N_\sigma$ not weakly connected.} Let $U$ be a weak component of $N_\sigma$, so $1\le|U|=m\le n-1$, and $T=\sigma(U)$. By Lemma~\ref{lem:component}, $\supp f\subseteq Z_{U,T}$. By Lemma~\ref{lem:split}, all support points have one $\alpha$-part $\alpha_0$, or all have one $\beta$-part $\beta_0$. In the first case only one $\alpha$-part occurs and $1<e!$, so $h=g(\alpha_0,\cdot)$ lies in $W_{n-m-e}(F)$ by \eqref{eq:fewalpha} in the proof of Lemma~\ref{lem:split}; it has $e!$ non-zeros, so $e\le n-m<n$. By induction $h=c\cdot\mathbf 1_{C_0}$ for an $(n-m-e)$-coset $C_0$ of $\Bij(P\setminus U,Q\setminus T)$, and $f=c\cdot\mathbf 1_C$ with $C=\{\rho:\rho|_U=\alpha_0,\ \rho|_{P\setminus U}\in C_0\}$, a coset with $m+(n-m-e)=d$ conditions. In the second case let $h=g(\cdot,\beta_0)$ and let $\psi$ be a check on $\Bij(U,T)$ with at most $e-1$ classes. Lemma~\ref{lem:tensor} with $\cA_2=\{P\setminus U\}$ and base point $\beta_0$ gives $\psi(h)=0$, because $g(\cdot,\beta)=0$ for $\beta\ne\beta_0$ leaves only $\pi_2=\mathrm{id}$. So $h\in W_{m-e}(F)$ has $e!$ non-zeros, $e\le m<n$, and induction finishes as before.

\emph{Case B: $N_\sigma$ is weakly connected for every $\sigma\in\supp f$.} Fix $\sigma\in\supp f$. Then $e\le\dich(N_\sigma)\le\Delta_{\max}(N_\sigma)+1\le e$, so equality holds in Theorem~\ref{thm:brooks} for $N_\sigma$, whose vertices are all $n$ positions. A directed cycle has $\dich=2<e$, and a symmetric complete digraph on all $n$ vertices has $\dich=n>e$. So $N_\sigma$ is a symmetric cycle of odd length on all $n$ positions. Its dichromatic number is $3$, so $e=3$, and $n\ge5$ as $n>e=3$ and $n$ is odd. This holds for every $\sigma\in\supp f$. As $\supp f$ has $e!=6$ points, it contains some $\rho\ne\sigma$, and $N_\rho$, a symmetric cycle, is symmetric. This contradicts Lemma~\ref{lem:cycle}. So Case B does not occur.
\end{proof}

The hypothesis $e\ge3$ is used in Lemma~\ref{lem:split} and to exclude directed cycles in Case~B.

\begin{example}\label{ex:e2}
Let $n\ge3$, $d=n-2$, $\tau_1=(1\ 2)$ and $\tau_2=(2\ 3)$. For a transposition $\tau=(a\ b)$, $\delta_\rho+\delta_{\rho\tau}$ is the indicator of the $(n-2)$-coset $\{\sigma:\sigma(i)=\rho(i)\ \forall i\ne a,b\}$. Hence
$f=\delta_{\mathrm{id}}-\delta_{\tau_1\tau_2}=(\delta_{\mathrm{id}}+\delta_{\tau_1})-(\delta_{\tau_1}+\delta_{\tau_1\tau_2})\in V_{n-2}(F)$
over every field, with $2=(n-d)!$ non-zeros. Its support is not an $(n-2)$-coset $\{\rho,\rho\tau\}$, because $\tau_1\tau_2$ is a $3$-cycle, not a transposition.
\end{example}

\section{The theorem of Liebler and Zimmermann}\label{sec:young}

\begin{proposition}\label{prop:char0}
If $F$ has characteristic $0$ or $p>n$, then $U_\mu(F)=W_\mu(F)=\bigoplus_{\lambda\trianglerighteq\mu}I_\lambda$, where functions are identified with elements of $F[S_n]$ and $I_\lambda$ is the block (two-sided ideal) of $F[S_n]$ belonging to the Specht module $S^\lambda$. In particular $V_d(F)=W_d(F)$.
\end{proposition}

The proof, from three standard facts on the representations of $S_n$, is in Appendix~\ref{app:char0}.

Concretely, for $\nu=(1^n)$ the code $KB^{(1^n)}\kappa_\lambda$ of Liebler and Zimmermann is the extension to $K$ of the pure closure in $\Z^{S_n}$ of the $\Z$-span of the functions $\sgn\odot\mathbf 1_C$, $C$ a Young coset of type $\mu=\lambda'$ (proof of Corollary~\ref{cor:lz}), where $(\sgn\odot f)(\rho)=\sgn(\rho)f(\rho)$. Here, for a subgroup $L$ of $\Z^X$, $X$ finite, with the pairing $\langle v,w\rangle=\sum_xv(x)w(x)$, the \emph{pure closure} of $L$ is $L^{\perp\perp}=\{v\in\Z^X:\langle v,w\rangle=0$ for every $w$ with $\langle w,L\rangle=0\}$, which equals $\{v\in\Z^X:qv\in L$ for some integer $q\ge1\}$.
The definitions of~\cite[pp.~49--54]{LZ} are these. $B$ is the set of sequences $(j_1,\dots,j_n)$ with entries in $\{1,\dots,m\}$, $B^\nu\subseteq B$ for a partition $\nu$ of $n$ with $m$ parts is the set of sequences of type $\nu$ (the value $s$ occurs $\nu_s$ times); the same words define $B^\alpha$ for every $\alpha=(\alpha_1,\dots,\alpha_m)$ of non-negative integers with sum $n$, not necessarily a partition. $\Z B$ is the free $\Z$-module with orthonormal basis $B$, on which $S_n$ acts by place permutation~\cite[p.~49]{LZ}. For $\nu=(1^n)$ the sequences of type $\nu$ are the permutations $x=(x(1),\dots,x(n))$, and $x\pi=x\circ\pi$. For a sequence $l'$ of type $\lambda'$ the stabilizer $(S_n)_{l'}$ is a Young subgroup $Y_\cB$ of type $\mu=\lambda'$, $\kappa_{l'}=\sum_{\pi\in Y_\cB}\sgn(\pi)\pi$, and $\Z B\kappa_\lambda=(\Z B\kappa_{l'}\Z S_n)^{\perp\perp}$~\cite[p.~51]{LZ}. Liebler and Zimmermann use $\Z B^\nu\kappa_\lambda$ from their Theorem~2.4~\cite[p.~51]{LZ} on without defining it separately there; we take it to be $\Z B\kappa_\lambda\cap\Z B^\nu$, which, as $\Z B$ is the orthogonal sum of the $S_n$-stable pieces $\Z B^\alpha$ over all such $\alpha$ (for example $122\in B^{(1,2)}$), and $x\kappa_{l'}\pi\in\Z B^\alpha$ for $x\in B^\alpha$, is also the pure closure in $\Z B^\nu$ of the span of the $x\kappa_{l'}\pi$ with $x\in B^\nu$, $\pi\in S_n$. Then $KB^\nu\kappa_\lambda$ is its extension of coefficients to $K$~\cite[p.~54]{LZ}.

\begin{corollary}[{\cite[Thm.~4.6]{LZ} at $\nu=(1^n)$}]\label{cor:lz}
Let $K$ be a field and $\lambda$ a partition of $n$, $\mu=\lambda'$. Then $\sgn\odot U_\mu(K)\subseteq KB^{(1^n)}\kappa_\lambda=\sgn\odot W_\mu(K)$, and the minimum weight of $KB^{(1^n)}\kappa_\lambda$ is $\prod_s\lambda'_s!=\prod_{s\ge1}s^{\lambda_s}$.
\end{corollary}

\begin{proof}
As a function on $S_n$, $x\kappa_{l'}$ is $\rho\mapsto\sgn(x^{-1}\rho)[\rho\in xY_\cB]$, that is $\sgn(x)\cdot(\sgn\odot\mathbf 1_{xY_\cB})$, and right translation replaces $\cB$ by its images. So the generators span $\sgn\odot U^\Z_\mu$ over $\Z$, where $U^\Z_\mu$ is the $\Z$-span of the Young-coset indicators of type $\mu$, and the code is the extension to $K$ of $\sgn\odot L$ with $L=(U^\Z_\mu)^{\perp\perp}$ ($\sgn\odot$ is an isometry). If $v\in L$, then $qv\in U^\Z_\mu$ for some integer $q\ge1$. Every check $\psi$ defining $W_\mu$ has integer coefficients and vanishes on $U^\Z_\mu$ (Lemma~\ref{lem:certmu}), so $q\psi(v)=0$, hence $\psi(v)=0$, and the image of $v$ in $K^{S_n}$ lies in $W_\mu(K)$. As $L$ is pure, it is a direct summand of $\Z^{S_n}$, so its extension to $K$ is the $K$-span of the images of its elements, which therefore lies in $W_\mu(K)$; and since $U^\Z_\mu\subseteq L$, it contains $U_\mu(K)$. Applying $\sgn\odot$ gives the two inclusions $\sgn\odot U_\mu(K)\subseteq KB^{(1^n)}\kappa_\lambda\subseteq\sgn\odot W_\mu(K)$. For the equality when $n\ge1$, let $M\subseteq\Z^{S_n}$ be the $\Z$-span of the indicators of the Young cosets of the types $\kappa\trianglerighteq\mu$. By Theorem~\ref{thm:grinberg} with $R=\Z$, $M$ is the set of $v\in\Z^{S_n}$ on which every check defining $W_\mu$ vanishes, so $M$ is pure: if $qv\in M$ with $q\ge1$, every check vanishes on $qv$, hence on $v$. As $U^\Z_\mu\subseteq M$, this gives $L\subseteq M$. Conversely, Theorem~\ref{thm:grinberg} with $R=\Q$ and Proposition~\ref{prop:char0} give $M\subseteq W_\mu(\Q)=U_\mu(\Q)$, so every $v\in M$ has an integer multiple $qv\in U^\Z_\mu$, $q\ge1$, and $v\in L$. So $L=M$, and its extension to $K$ is the $K$-span of the images of the generators of $M$, which is $\sum_{\kappa\trianglerighteq\mu}U_\kappa(K)=W_\mu(K)$ by Theorem~\ref{thm:grinberg} with $R=K$. The first version of this note proved only the two inclusions; together with Proposition~\ref{prop:char0} they give the equality when the characteristic of $K$ is $0$ or greater than $n$. Multiplying coordinates by signs keeps supports, so for $n\ge1$ Theorem~\ref{thm:young}(b) and a Young coset give minimum weight $\prod_j\mu_j!$; for $n=0$ there is one coordinate, the empty sequence, the generator $x\kappa_{l'}$ is $x$, the code is $K$, which is $W_\mu(K)$ as no check defines $W_\mu$ here (the only type $\theta$ is empty and $\mu\dom\theta'$), and its minimum weight is $1$, the empty product. Finally $\prod_s\lambda'_s!=\prod_s\prod_{i:\lambda_i\ge s}i=\prod_ii^{\lambda_i}$.
\end{proof}

\begin{proposition}[Lemma~4.5 of~\cite{LZ} fails]\label{prop:lemma45}
For $\nu$ with $m$ parts and $1\le t\le m$, Liebler and Zimmermann define $p_t:\Z B^\nu\to\Z B^{\nu(t)}$, where $\nu(t)$ is $\nu$ with its $t$-th part lowered by $1$ and not re-sorted (for $\nu=(2,2)$, $\nu(1)=(1,2)$; $B^{\nu(t)}$ as defined above for such sequences of multiplicities), by sending a sequence $(j_1,\dots,j_n)$ to $(j_1,\dots,j_{n-1})$ if $j_n=t$ and to $0$ otherwise~\cite[p.~53]{LZ} (they write $\pi_t$), and their Lemma~4.5~\cite[p.~63]{LZ} states: if $0\ne c\in KB^\nu\kappa_\lambda$, then $p_i(c)\ne0$ for $\lambda'_1$ distinct $i\in\{1,\dots,m\}$. For every field $K$, every $n\ge3$ and every $\lambda=(d+1,1^{n-d-1})$ with $1\le d\le n-2$ (so $\lambda'_1=n-d\ge2$) there is a non-zero $c\in KB^{(1^n)}\kappa_\lambda$ with $p_t(c)\ne0$ for exactly one $t$. For $n=3$, $\lambda=(2,1)$: $c=123-213$ at $\nu=(1^3)$, and $c=121-211$ at $\nu=\lambda=(2,1)$.
\end{proposition}

\begin{proof}
For $n=3$ take $l'=112$, whose stabilizer is $\{\mathrm{id},(1\,2)\}$; then $c=123\,\kappa_{l'}=123-213$ is a generator, non-zero over every field, $p_3(c)=12-21\ne0$, and $p_1(c)=p_2(c)=0$ because both sequences end in $3$. At $\nu=\lambda=(2,1)$ (so $m=2$), $121\,\kappa_{l'}=121-211$ is a generator (a polytabloid), $p_1$ of it is $12-21\ne0$ and $p_2$ of it is $0$. In general, let $C$ be a $d$-coset that prescribes the value at position $n$, say $\rho(n)=t$. By the proof of Corollary~\ref{cor:lz}, $\sgn\odot\mathbf 1_C$ is $\pm$ a generator of $KB^{(1^n)}\kappa_\lambda$ (the stabilizer of $l'$ is $\Sym(A)$, $A$ the $n-d$ free positions), and all its sequences end in $t$.
\end{proof}

\begin{example}[Equality for Young types]\label{ex:fail21}
Theorem~\ref{thm:eq} does not extend to all Young types. Let $\mu$ have a part $2$ and a part $1$, and let $\mu^a$ be $\mu$ without these two parts. Split $[n]=U\cup U^c$ with $|U^c|=3$, let $C$ be a Young coset of type $\mu^a$ in $\Sym(U)$, and let $w=\delta_{\mathrm{id}}-\delta_{\tau_1\tau_2}$ on $\Sym(U^c)\cong S_3$ as in Example~\ref{ex:e2}, a difference of two Young-coset indicators of type $(2,1)$. The product of a Young coset of type $\mu^a$ on $U$ and one of type $(2,1)$ on $U^c$ is a Young coset of type $\mu$, so $f=\mathbf 1_C\otimes w$ (equal to $\mathbf 1_C(\rho|_U)\,w(\rho|_{U^c})$ if $\rho(U)=U$, and $0$ otherwise) lies in $U_\mu(F)$ for every field and has $2\prod_j\mu^a_j!=\prod_j\mu_j!$ non-zeros. Its support $S=C\times\{\mathrm{id},\tau_1\tau_2\}$ is not a coset $xH$ of a subgroup: for $x\in S$ the projection of $x^{-1}S$ to $\Sym(U^c)$ is $\{\mathrm{id},\tau_1\tau_2\}$ or $\{\mathrm{id},(\tau_1\tau_2)^{-1}\}$, not a group. So $f$ is not a multiple of a Young-coset indicator. The equality case is not settled here for the non-hook types $\mu$ that do not have both a part $2$ and a part $1$, for example $\mu=(3,3)$.
\end{example}

\section{Small characteristic}\label{sec:char2}

\begin{proposition}\label{prop:w22}
Let $F$ be a field of characteristic $2$, $n\ge4$ and $\mu=(2,2,1^{n-4})$. The indicator $f$ of $\Sym(\{1,2,3\})=\{\sigma\in S_n:\sigma(i)=i\text{ for }i\ge4\}$ lies in $W_\mu(F)$ but not in $U_\mu(F)$. For $n=4$ its support is $\{1234,\,1324,\,2134,\,2314,\,3124,\,3214\}$ in one-line notation.
\end{proposition}

\begin{proof}
$f$ is the indicator of a Young coset of type $\kappa=(3,1^{n-3})$, and $\kappa\trianglerighteq\mu$. Every check defining $W_\mu$ is one defining $W_\kappa$: if $\mu\ndom\theta'$, then $\kappa\dom\theta'$ would give $\mu\dom\kappa\dom\theta'$. So $f\in U_\kappa(F)\subseteq W_\kappa(F)\subseteq W_\mu(F)$ by Lemma~\ref{lem:certmu}. Let $g$ be the indicator of the alternating group and $\langle a,b\rangle=\sum_\sigma a(\sigma)b(\sigma)$. A Young coset of type $\mu$ is $xY$ with $Y=\{\mathrm{id},(a\,b),(c\,d),(a\,b)(c\,d)\}$, so it contains exactly two even permutations and $\langle g,\mathbf 1_{xY}\rangle=2=0$ in $F$. But $\langle g,f\rangle=3=1$ in $F$, as $\Sym(\{1,2,3\})$ has three even elements. So $f\notin U_\mu(F)$.
\end{proof}

By Proposition~\ref{prop:char0}, $f\in U_\mu(\Q)$, so an integer multiple of $f$ lies in $U^\Z_\mu$ and $f$ lies in its pure closure. Hence, for $\lambda=\mu'=(n-2,2)$ and $K$ of characteristic $2$, the code $KB^{(1^n)}\kappa_\lambda$ of Corollary~\ref{cor:lz} contains $f=\sgn\odot f$, which is not in the $K$-span of the original signed Young-coset generators $x\kappa_{l'}\pi$ (that span is $\sgn\odot U_\mu(K)$, the code before saturation). So for this family and every $n\ge4$ the saturated code, which is $\sgn\odot W_\mu(K)$ by Corollary~\ref{cor:lz}, strictly contains the span of the generators of the fixed type $\mu$, and the six-point function $f$ is a witness. This is what the bound of Theorem~\ref{thm:young} for the whole kernel $W_\mu$ is needed for: a bound for $U_\mu(K)$ alone would not give the minimum weight of this code. In the terms of Theorem~\ref{thm:grinberg} below, $f$ is the indicator of a Young coset of the type $(3,1^{n-3})\triangleright\mu$.

For a commutative ring $R$ define $U_\kappa(R)$ and $W_\mu(R)\subseteq R^{S_n}$ as in Section~\ref{sec:prelim}, with $R$ in place of $F$ ($R$-spans and common kernels in $R^{S_n}$), and let $f^\lambda$ be the number of standard Young tableaux of shape $\lambda$.

\begin{theorem}[{Grinberg~\cite[Thm.~6.8.48]{Gri}}]\label{thm:grinberg}
Let $R$ be a commutative ring, $n\ge1$ and $\mu$ a partition of $n$. Then $W_\mu(R)=\sum_{\kappa\trianglerighteq\mu}U_\kappa(R)$, and this is a free $R$-module of rank $\sum_{\lambda\trianglerighteq\mu}(f^\lambda)^2$. In particular $V_d(F)=W_d(F)$ for every field $F$ and $0\le d\le n$.
\end{theorem}

The proof, a translation of Grinberg's notation, is in Appendix~\ref{app:grinberg}.

The first version of this note (December 2026) ended with the question whether $V_d(\F_p)=W_d(\F_p)$ for all $n$, $d$ and primes $p\le n$. Theorem~\ref{thm:grinberg} answers it, and the answer was already in the literature: Theorem~6.8.48 is in version~2 of Grinberg's notes, posted on 20 November 2026~\cite{Gri}. For fields of characteristic $0$ or $p>n$ the equality is also contained in Proposition~\ref{prop:char0}. Proposition~\ref{prop:w22} shows that the summands with $\kappa\triangleright\mu$ cannot all be left out in general: for the non-hook type $(2,2,1^{n-4})$ in characteristic $2$, $U_\mu(F)$ alone is smaller than $W_\mu(F)$.

\appendix

\section{Proof of Proposition 5.1}\label{app:char0}

In this appendix functions $f:S_n\to F$ are identified with the elements $\sum_xf(x)x$ of the group algebra $F[S_n]$, which carries the symmetric bilinear form $\langle a,b\rangle=\sum_xa(x)b(x)$, and $M^\mu$ is the permutation module of $S_n$ on the cosets of a Young subgroup of type $\mu$. For $F$ of characteristic $0$ or $p>n$ we use three facts.
\begin{enumerate}[(i)]
\item $F[S_n]$ is semisimple (Maschke), and the Specht modules $S^\lambda$, $\lambda\vdash n$, are absolutely irreducible, self-dual and pairwise non-isomorphic, and every irreducible module is one of them. In characteristic $0$ this is~\cite[4.12]{Jam78}, stated over $\Q$; absolute irreducibility keeps the modules irreducible and pairwise non-isomorphic over $F$, and $\sum_\lambda(\dim S^\lambda)^2=n!$ shows that there are no others. In characteristic $p>n$ the modules $D^\lambda=S^\lambda/(S^\lambda\cap S^{\lambda\perp})$, $\lambda$ $p$-regular, are absolutely irreducible, self-dual, pairwise non-isomorphic, and every irreducible module is one of them~\cite[11.5]{Jam78}; here every $\lambda\vdash n$ is $p$-regular, and $\sum_\lambda(\dim D^\lambda)^2=n!=\sum_\lambda(\dim S^\lambda)^2$ with $\dim D^\lambda\le\dim S^\lambda$ ($\dim S^\lambda$ is independent of the field~\cite[8.5]{Jam78}) gives $D^\lambda=S^\lambda$.
\item The multiplicity of $S^\lambda$ in $M^\mu$ does not depend on the field~\cite[17.14]{Jam78}, equals the number of semistandard $\lambda$-tableaux of type $\mu$~\cite[14.1]{Jam78}, and is positive if and only if $\lambda\trianglerighteq\mu$ (Kostka positivity; see e.g.~\cite[Sect.~5.2]{Pan23}).
\item $S^\lambda\otimes\sgn$ is the dual of $S^{\lambda'}$~\cite[8.15]{Jam78}, hence isomorphic to it by (i).
\end{enumerate}

\begin{proof}[Proof of Proposition~\ref{prop:char0}]
\emph{Step 1: $U_\mu=\bigoplus_{\lambda\trianglerighteq\mu}I_\lambda$.} The indicator of $xY_\cB$ is $x\eta_\cB$ with $\eta_\cB=\sum_{\pi\in Y_\cB}\pi$, and $x\eta_{\rho^{-1}(\cB)}=x\rho^{-1}\eta_\cB\rho$; so $U_\mu$ is the two-sided ideal generated by $\eta_\cB$ for one $\cB$ of type $\mu$, and since $F[S_n]\eta_\cB\cong M^\mu$ it is $\bigoplus_{\lambda\trianglerighteq\mu}I_\lambda$ by (ii).

\emph{Step 2: the checks defining $W_\mu$ span $\bigoplus_{\zeta\in Z}I_\zeta$, where $Z=\{\zeta:\zeta\dom\theta'\text{ for some }\theta\text{ with }\mu\ndom\theta'\}$.} We have $\chi_{\sigma,\cA}(f)=\langle f,\sigma\kappa_\cA\rangle$ with $\kappa_\cA=\sum_{\pi\in Y_\cA}\sgn(\pi)\pi$. The span of the $\sigma\kappa_\cA$ over all $\sigma$ and all $\cA$ of type $\theta$ is the two-sided ideal generated by $\kappa_\cA$, and $F[S_n]\kappa_\cA\cong\sgn\otimes M^\theta$ has the constituents $S^\zeta$ with $\zeta\dom\theta'$, by (ii) and (iii); so that ideal is $\bigoplus_{\zeta\dom\theta'}I_\zeta$, and the sum over the types $\theta$ with $\mu\ndom\theta'$ is $\bigoplus_{\zeta\in Z}I_\zeta$.

\emph{Step 3: $W_\mu=\bigoplus_{\zeta\trianglerighteq\mu}I_\zeta$.} The form $\langle\,,\rangle$ is non-degenerate on $F[S_n]$, and the blocks are pairwise orthogonal for it ($\langle a,b\rangle$ is the coefficient of the identity in $a\cdot\sum_xb(x)x^{-1}$, and each block is closed under $x\mapsto x^{-1}$). As $F[S_n]=\bigoplus_\zeta I_\zeta$, the orthogonal complement of $\bigoplus_{\zeta\in Z}I_\zeta$ is therefore $\bigoplus_{\zeta\notin Z}I_\zeta$, and by Step 2 this complement is $W_\mu$. If $\zeta\trianglerighteq\mu$ then $\zeta\notin Z$ by transitivity; if $\zeta\not\trianglerighteq\mu$ then $\theta=\zeta'$ shows $\zeta\in Z$. Hence $W_\mu=\bigoplus_{\zeta\trianglerighteq\mu}I_\zeta$, which is $U_\mu$ by Step 1.
\end{proof}

\section{Proof of Theorem 6.2}\label{app:grinberg}

\begin{proof}[Proof of Theorem~\ref{thm:grinberg}]
We translate the statement of~\cite[Thm.~6.8.48]{Gri}. We identify $f:S_n\to R$ with $\sum_\rho f(\rho)\rho\in R[S_n]$. Grinberg uses the form with $\langle u,v\rangle=[u=v]$ for $u,v\in S_n$, so $\langle f,a\rangle=\sum_\rho f(\rho)a(\rho)$; for a subset $V$, $V^\perp$ is the set of $f$ with $\langle f,v\rangle=0$ for every $v\in V$~\cite[Defs.~6.8.16, 6.8.28]{Gri}. For two tableaux $U,V$ of the same shape $\lambda\vdash n$ (filled with $1,\dots,n$), $\nabla^{\mathrm{Row}}_{V,U}$ is the sum of the $u\in S_n$ with $u(\mathrm{Row}(i,U))=\mathrm{Row}(i,V)$ for every $i$, and $\nabla^{-\mathrm{Col}}_{V,U}$ is the sum of the $\sgn(u)\,u$ over the $u\in S_n$ with $u(\mathrm{Col}(j,U))=\mathrm{Col}(j,V)$ for every $j$~\cite[Prop.~6.8.4]{Gri}. The first is the indicator of a Young coset of type $\lambda$, and every Young coset $\{\rho:\rho(A_j)=B_j\ \forall j\}$ of type $\lambda$ is of this form (take the rows of $U$ to be the $A_j$ and those of $V$ the $B_j$). For the second, let $\cA$ be the set partition of $[n]$ into the columns of $U$, of type $\theta=\lambda'$, and $u_0$ one of the summands; the summands are the $u_0\pi$ with $\pi\in Y_\cA$, so $\langle f,\nabla^{-\mathrm{Col}}_{V,U}\rangle=\sgn(u_0)\,\chi_{u_0,\cA}(f)$. Every pair $(\sigma,\cA)$ with $\cA$ of type $\theta$ arises in this way: take $U$ with the classes of $\cA$ as its columns (shape $\theta'$) and $V$ the tableau with entries $\sigma(U)$. Let $X=\{\lambda\vdash n:\lambda\trianglerighteq\mu\}$ and $Y$ the set of the other partitions of $n$. They satisfy Grinberg's non-dominance condition: if $\lambda\in X$, $\nu\in Y$ and $S_i(\lambda)\le S_i(\nu)$ for every $i$, then $\mu\dom\lambda\dom\nu$, so $\nu\in X$, which is false. For $\lambda=\theta'$, the condition $\lambda\in Y$ says $\mu\ndom\theta'$. So Grinberg's $\mathcal F^{-\mathrm{Col}}_{\mathrm{all},Y}$ is the $R$-span of the checks defining $W_\mu$, viewed as elements of $R[S_n]$, and his $\mathcal F^{\mathrm{Row}}_{\mathrm{all},X}$ is $\sum_{\kappa\trianglerighteq\mu}U_\kappa(R)$. Parts (b) and (a) of~\cite[Thm.~6.8.48]{Gri} give
\[
W_\mu(R)=\big(\mathcal F^{-\mathrm{Col}}_{\mathrm{all},Y}\big)^\perp=\big(\mathcal F^{-\mathrm{Col}}_{\mathrm{std},Y}\big)^\perp=\mathcal F^{\mathrm{Row}}_{\mathrm{std},X}=\mathcal F^{\mathrm{Row}}_{\mathrm{all},X}.
\]
Here $\mathcal F^{\mathrm{Row}}_{\mathrm{std},X}$ is spanned by the $\nabla^{\mathrm{Row}}_{V,U}$ with $U,V$ standard of a shape $\lambda\in X$, and these are part of the row Murphy basis of $R[S_n]$~\cite[Thm.~6.8.14]{Gri}; so it is free of rank $\sum_{\lambda\in X}(f^\lambda)^2$. For $0\le d\le n-1$ and the hook $\mu=(n-d,1^d)$, every $\kappa\trianglerighteq\mu$ has $\kappa_1\ge n-d$. A Young coset $\{\rho:\rho(A_j)=B_j\ \forall j\}$ of type $\kappa$, with $|A_1|=\kappa_1$, is the disjoint union, over the bijections $\beta:[n]\setminus A_1\to[n]\setminus B_1$ with $\beta(A_j)=B_j$ for $j\ge2$, of the $(n-\kappa_1)$-cosets $\{\rho:\rho=\beta\text{ on }[n]\setminus A_1\}$, and an $(n-\kappa_1)$-coset with $n-\kappa_1\le d$ is a disjoint union of $d$-cosets (proof of Lemma~\ref{lem:poly}). So $\sum_{\kappa\trianglerighteq\mu}U_\kappa(F)=U_\mu(F)=V_d(F)$, and Lemma~\ref{lem:hook} gives $W_\mu(F)=W_d(F)$. For $d=n$ both spaces consist of all functions.
\end{proof}

\section*{AI use statement}

AI systems are not authors. The author directed the project and is responsible for this note. The results, proofs and text were produced by Anthropic's Claude models through Claude Code: Claude Opus 5.5 found and proved the results not credited to others and drafted the text, and Claude Sonnet 5.5 located the paper of Liebler and Zimmermann. Separate Claude Opus 5.5 instances re-derived the proofs and recomputed small cases with their own programs (these computations are checks only; no proof in this note relies on them); two further separate instances read the final note as referees, checked each cited statement at its page, and their corrections were applied. OpenAI models, run through the Codex command-line tool, read pre-publication drafts; every item they raised was checked, and each confirmed item was repaired. For this version, Claude Opus 5.5 found the answer to the question that closed the first version in Grinberg's notes, and an OpenAI model reading the first version as a referee gave the same answer independently, through Murphy's basis. A Google Gemini model read the near-final note as a referee; each point it raised was checked at its line, and none was an error in a statement or a proof. These agent checks are not peer review.

\end{document}